\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr,titlesec,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Graph distances and matrix rank},pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written by OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={graph metrics, rank distance, multilinear matroids, undecidability},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\large\bfseries\color{coal}}{\thesection}{.75em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{6pt}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\GL}{GL}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}

\newcommand{\emp}{\varnothing}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Graph distances and matrix rank\par}
\vspace{8pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{11pt}
\small\textbf{Abstract.}
Every graph of diameter two admits a placement of its vertices in a matrix
space for which the rank of each difference is proportional to distance.
At diameter three, even for bipartite graphs, both existence and arbitrarily
accurate approximation are undecidable. The same threshold holds for
real orthogonal projections of rank half their order. We give a graph
on 2,183 vertices for which the infimum relative error for $N\times N$ matrices is
$\Theta(1/N)$.
The proof recovers sums of subspaces from shortest paths. The same
estimate realizes the closed cone of linear ranks as an exposed face
of a cone of rank distances.\par
\endgroup

\section{The diameter threshold}

Let $G$ be a finite connected simple graph with shortest-path distance $d$.
Fix a field $\F$.
For matrices $A_v\in\F^{N\times N}$ and a real scale $c>0$, define the
relative error to be
\begin{equation}\label{error}
 \max_{u\ne v}\left|\frac{\rk(A_u-A_v)}{c\,d(u,v)}-1\right|.
\end{equation}
Take the error to be zero on a single vertex. An \emph{exact} realization
has error zero. A \emph{limiting} realization
is a sequence with errors tending to zero, allowing $N$ and $c$ to vary.

\begin{theorem}\label{main}
Over every fixed field the following statements hold.
\begin{enumerate}
\item Every graph of diameter at most two has an exact realization.
\item On bipartite graphs of diameter three, exact realizability is
undecidable. The graphs admitting a limiting realization are not even
computably enumerable.
\end{enumerate}
Both statements hold also for idempotents of rank $N/2$, and over the
reals for orthogonal projections of rank $N/2$ or symmetric orthogonal
matrices of trace zero. For positive diameter $D$, one may in addition
prescribe $c=N/D$.
\end{theorem}

Section~\ref{maps} gives a graph on $22$ vertices forcing relative
error at least $1/127$. The graph in Section~\ref{gap} admits a
limiting realization but no exact one.
Both examples use the same four levels. A vertex at
distance one from a chosen origin represents a subspace. A vertex at
distance two can force three such subspaces to have the same pairwise
sum. The last unit of distance lets us require a fourth subspace to be
independent of this sum.

\topic{Background}
Dowling's geometries \cite{dowling} encode multiplication by incidences.
K\"uhne and Yashfe proved undecidability for multilinear matroids
\cite{ky} and for almost multilinear matroids \cite{kya}. We follow
their strategy of using finite quotients for exact representations and
approximate permutations for limits. Ganz \cite[Theorems 1.2 and 14.3]{ganz}
gives rank-three matroids separating exact and approximate representation
and proves hardness results even under a promise of approximation.
Our decision problems take the shortest-path metric of a graph as input.
We give a direct reduction using a sparse incidence graph, one strip per
relation and one triangle whose product must have no nonzero fixed vector
in an exact model.

\section{Two distances}

For subspaces of a finite-dimensional space put
\[
 \rho(U,W)=\dim U+\dim W-2\dim(U\cap W)
          =2\dim(U+W)-\dim U-\dim W .
\]
This is a metric. Indeed the loss $\dim U-\dim(U\cap W)$ is at most
the sum of the corresponding losses from $U$ to $V$ and $V$ to $W$,
by intersecting first with $V$ and then with $W$. Sum with the bound in the opposite direction. Adding the same space $Z$ to both arguments contracts
$\rho$, since the image of $U+Z$ modulo $W+Z$ is a quotient of the
image of $U$ modulo $W$.

\begin{lemma}\label{proj}
A finite family of subspaces in dimension $m$ gives idempotents in
dimension $m$ whose rank distances are $\rho$, allowing a finite
extension of the field. Over $\R$ ordinary orthogonal projections work.
Conversely, graphs of matrices of order $N$ give $N$-spaces in dimension
$2N$ with distances twice the rank distances.
\end{lemma}
\begin{proof}
Choose a nondegenerate bilinear form whose restriction to every member
of the family is nondegenerate. For a matrix $B$ with basis columns for each member,
$\det(B^{\mathsf T}HB)$ is a nonzero polynomial in the entries of the
form $H$, since that basis extends to a basis of the ambient space.
Include the ambient space in the list. The product is nonzero somewhere
over an infinite field or a sufficiently large finite extension, by
the univariate root bound applied successively. A finite field $k$ can always be enlarged by adjoining
a root of $1+\prod_{a\in k}(X-a)$ and iterating. Over $\R$ take $H=I$.

Project onto $U$ along its right annihilator $U^\perp$. The kernel of
$P_U-P_W$ is
\[
 (U\cap W)\oplus (U+W)^\perp .
\]
Indeed the common projected value is in the intersection and the
remainder is killed by both projections. Counting dimensions gives
the assertion. Two graphs intersect in a copy of the kernel of the
matrix difference, which proves the converse.
\end{proof}

Restriction of scalars multiplies all ranks and orders by the extension
degree. Idempotents of varying rank can be replaced by
$P\oplus(I-P)$, doubling order and distances. Over $\R$ the replacement
$P\mapsto 2P-I$ on half-rank orthogonal projections gives the reflections
of Theorem~\ref{main}. Thus each conversion preserves the ratio of scale
to order. In particular graph subspaces convert arbitrary matrices to
half-rank projections.

\begin{proposition}\label{easy}
Any assignment of $1$ and $2$ to the unordered pairs of $n\ge3$ points
has an exact realization of order $2^{n-2}$ at scale $2^{n-3}$ over
every field.
\end{proposition}
\begin{proof}
Label one point $0$. In dimension $m=n-1$ take $v_0=0$ and
$v_i=e_i$ for $1\le i\le m$. Let $b_{ij}$ be $1$ for a long pair and
$0$ for a short pair. Take $\ell_0=0$ and linear forms satisfying
\[
 \ell_i(e_i)=b_{0i}\quad(i>0),\qquad
 \ell_i(e_j)=b_{0i}+b_{0j}-b_{ij},\quad \ell_j(e_i)=0\quad(0<i<j).
\]
On the exterior algebra let $D_i$ be left multiplication by $v_i$
plus contraction by $\ell_i$. Use as the matrix at $i$ its restriction
from even to odd degree, with fixed bases. For a difference put
$v=v_i-v_j$, $\ell=\ell_i-\ell_j$ and $D=D_i-D_j$. The identity
$\iota_\ell(v\wedge x)=\ell(v)x-v\wedge\iota_\ell x$ and the two
square-zero identities give $D^2=b_{ij}I$ in every characteristic.

Thus a long difference is invertible between the parity spaces.
For a short difference split the underlying space as $\F v\oplus W$.
Since $\ell(v)=0$, the image of the even part of $\bigwedge W$ under
$D$ has dimension $2^{m-2}$, by its component containing $v$.
It is the entire image from even degree, since for odd $y\in\bigwedge W$
\[
 D(v\wedge y)=-v\wedge\iota_\ell y=-D(\iota_\ell y).
\]
This gives the claimed ranks.
\end{proof}

For a complete graph choose distinct scalars in a finite extension,
then restrict scalars. All distinct differences have full rank.
This proves the first assertion of Theorem~\ref{main}, including its
normalization. More generally every finite metric with ratio of largest
to smallest positive distance at most two has a limiting realization.
After rescaling into $[1,2]$, round the entries on a common grid of mesh $1/k$. For an entry $1+j/k$ use $j$ long and
$k-j$ short pairs in the corresponding position of $k$ equal-order blocks.
Their direct sum realizes the rounded array. Rational ratios give equality for some $k$.
Two points are immediate.

\section{What a geodesic determines}\label{geodesic}

Write $d(A,B)=\rk(A-B)$ for maps with common source and target, and
$[A,B,C]=d(A,B)+d(B,C)-d(A,C)$. Put $U_A=\im A$.

\begin{lemma}\label{join}
The image of $U_B$ in the quotient by $U_A+U_C$ has dimension at most
$[A,B,C]$. In particular
\begin{equation}\label{joinbound}
 \rho(U_B,U_A+U_C)
 \le [A,B,C]+[0,A,B]+[0,C,B].
\end{equation}
\end{lemma}
\begin{proof}
Modulo $U_A+U_C$ the maps $B-A$ and $B-C$ agree with $B$.
The row space of the resulting composite lies in the intersection
of the row spaces of $B-A$ and $B-C$. Their sum contains the row space
of $A-C$, proving the first bound. For the reverse loss in $\rho$,
the dimension of $U_A+U_C$ modulo $U_B$ is at most the sum of the
two individual image dimensions there. Apply the first bound twice.
\end{proof}

\topic{Flats}
Let $r$ be the rank function of a finite simple matroid on a nonempty
set $E$. It is integer-valued, monotone and submodular, with
$r(\emp)=0$. Singletons have rank one and distinct pairs have rank two.
Write $\cl S$ for the set of elements that do not increase $r(S)$
when adjoined. By submodularity all these elements can be
adjoined together at zero cost, and $\cl$ is monotone and idempotent.
A flat is a closed set, and $F\vee J=\cl(F\cup J)$.
In the graph of flats connect each flat to its one-rank extensions.
Then
\begin{equation}\label{flats}
 d(F,J)=2r(F\cup J)-r(F)-r(J).
\end{equation}
Indeed one can climb from either flat to their join by adding elements
and closing. For fixed $F$, a step up from $J$ increases the union
rank by zero or one by submodularity, so the right side changes by
exactly one in absolute value. The graph is bipartite by rank parity
and has diameter $r(E)$, since $r(F\cup J)\le r(F)+r(J)$ and the
bottom and top attain the bound.

\begin{proposition}\label{transfer}
The graph of flats has an exact realization precisely when there are
subspaces $V_i$ over the same field and an integer $c>0$ with
\begin{equation}\label{mult}
 \dim\sum_{i\in S} V_i=c\,r(S)\qquad(S\subseteq E).
\end{equation}
The limiting version is equivalent to \eqref{mult} with errors $o(c)$
along a sequence. Both equivalences hold with the matrix scale fixed
to order divided by diameter.
\end{proposition}
\begin{proof}
Call \eqref{mult} a multilinear representation. Put
$U_F=\sum_{i\in F}V_i$. An error at most $\eta c$ in
\eqref{mult} gives error at most $4\eta c$ in $\rho(U_F,U_J)$
relative to the target $c\,d(F,J)$, by \eqref{flats}. Use
Lemma~\ref{proj} in the total span. Its dimension is $c\,r(E)+O(\eta c)$,
so the prescribed scale works too, with an additional error at most
$\eta c$ before any scalar restriction or doubling.

Conversely translate the bottom matrix to zero and use the images
$U_F$. With additive distance errors at most $\eta c$, their dimensions
differ from $c\,r(F)$ by at most $\eta c$. For $B=F\vee J$, all three
paths in \eqref{joinbound} are geodesics in the target, whence
\[
 \rho(U_B,U_F+U_J)\le 9\eta c.
\]
Starting with singleton flats, iterate this estimate along any ordering
of $S$. Contraction under addition shows that the rank error for the
sum of the singleton images is at most $(1+9|S|)\eta c$.
In a sequence with $\eta\to0$ the dimension at a fixed singleton is
a positive integer eventually and has ratio to $c$ tending to one.
Use it as the scale. For equality it already equals $c$.
\end{proof}

\section{A sparse family of diameter three}\label{sparse}

Take a connected simple graph $K$ with a distinguished triangle $C$.
Call every triangle except $C$ a face. Introduce a point $p_i$ for each
vertex and a point $q_{ij}=q_{ji}$ for each edge. List the triples
\begin{equation}\label{triples}
 \{p_i,p_j,q_{ij}\}\quad(ij\text{ an edge}),\qquad
 \{q_{ij},q_{jk},q_{ki}\}\quad(ijk\text{ a face}).
\end{equation}
No pair occurs twice. These are all the three-point lines of a simple
rank-three matroid $M_K$. Indeed take all sets of size at most two and
all unlisted triples as the independent sets. For augmentation from a
pair to a triple, at most one element is forbidden outside the pair,
and an independent triple containing the pair cannot use that element.
The three edge points of $C$ form an independent triple.

Keep the listed lines and just one two-point line, through two edge
points of $C$. Denote by $G_K$ the graph on these lines, all points,
a bottom $O$ and a top $T$. Join $O$ to every point, $T$ to every
line, and each point to the lines containing it. This is an isometric
subgraph of the graph of flats. Two points go through $O$, two lines
through $T$, and a nonincident point and line have distance three
via either $O$ or $T$. Each point belongs to a retained line.
The graph has diameter three and is bipartite. Its number of vertices
and edges is linear in the total number of vertices, edges and faces
of $K$.

\begin{lemma}\label{local}
In an exact realization of $G_K$, translate $O$ to zero. The images
of the point matrices have dimension $c$ and every distinct pair
spans $2c$. Each listed triple spans $2c$. The three vertex points of
any triangle and the three edge points of $C$ each span $3c$.
For a limiting realization all these assertions hold with errors $o(c)$.
\end{lemma}
\begin{proof}
A pair sum has dimension at least the rank of the difference and at
most the sum of the individual ranks. For two points on a retained line
their image sum agrees with the line image by Lemma~\ref{join}. A listed triple is the union of two such
pairs on the same line. For a point outside this line its image plus the line image agrees
with the top image, again by the lemma. Two axes $p_i,p_j$ of a
triangle have a retained line missing the third axis. The extra
two-point line does the same job for the edge points of $C$.
With distance errors at most $\eta c$ each sum substitution costs at
most $9\eta c$ in $\rho$. Adding a common summand contracts $\rho$. The sum of a triple takes at most two
substitutions, and the final line or top dimension has error at most
$\eta c$, giving $19\eta c$ in all.
\end{proof}

\topic{Extremality}
In fact $d_{G_K}$ spans an extreme ray even in the cone of all
pseudometrics on this vertex set. In a decomposition into two
pseudometrics, each summand preserves every tight triangle.
Write $h_x$ for distance from $O$ in one summand. On a retained line
$L$ with points $x,y$, comparing the paths from $x$ to $y$ through
$O$ and $L$ gives $h_L=h_x+h_y$, since $x,y$ are between $O$ and $L$.
On a three-point line all three values are therefore equal.
The first triples in \eqref{triples} connect all points, giving a
common value $u$, and every $h_L=2u$. Comparing the paths between
a nonincident point and line through $O$ and $T$ gives
$3u=2h_T-3u$. Thus each edge has length $u$ and each distance is
$u$ times its original value.

\section{Linear maps around triangles}\label{maps}

Give each edge $ij$ a label $T_{ij}\in\GL_m(\F)$ with $T_{ji}=T_{ij}^{-1}$.
Act on rows in traversal order. For a closed walk $W$ put
\[
 \lambda(W)=\rk(T_W-I),\qquad T_W=\prod_{ij\ {\rm along}\ W} T_{ij}.
\]
Cyclic shifts conjugate the product and reversal inverts it, preserving
$\lambda$. We seek labels with
\begin{equation}\label{hol}
 \lambda(F)=0\quad(F\text{ a face}),\qquad \lambda(C)=m .
\end{equation}
For limits replace $0$ by $o(m)$ and $m$ by $m-o(m)$ in \eqref{hol}.

These labels are matrix gains. Farr\`as \cite[Theorem 3.6(a)]{farras}
represents the frame matroid when every cycle product is either the
identity or has no nonzero fixed vector. We impose conditions only on
triangles. Projection to dimension $3m$ lets us ignore longer cycles.
The reverse direction below recovers gains with explicit rank bounds
from approximate graph distances.

\begin{proposition}\label{labels}
For $G_K$, exact matrix realizability is equivalent to \eqref{hol}
for some $m\ge1$. Limiting realizability is equivalent to the limiting
conditions. The same tests apply to the full graph of flats of $M_K$.
The forward construction from labels allows the scale $N/3$.
\end{proposition}
\begin{proof}
\emph{From labels to spaces.}
Start with the direct sum of one $m$-space $V_i$ per vertex and put
\[
 p_i=V_i,\qquad q_{ij}=\{(x,-xT_{ij}):x\in V_i\}\subset V_i\oplus V_j .
\]
Reversing an edge gives the same space. Distinct pairs span $2m$,
as seen from their supports and the invertible coordinate maps.
With two axes and one edge, dependence occurs precisely at the
endpoints of that edge. With two edges and an axis, remove a leaf
distinct from the marked axis. Its coordinate forces the corresponding
edge vector to be zero in any relation. The same argument handles
three edges forming a forest. Three axes are independent.

For a triangle $ijk$, cancellation in the three coordinates determines
the other two edge parameters from the first and requires
$x=xT_{ij}T_{jk}T_{ki}$. Thus the span of these three edge spaces has
dimension
\begin{equation}\label{cycle}
 3m-\dim\ker(T_{ij}T_{jk}T_{ki}-I)=2m+\lambda(ijk).
\end{equation}
Thus all ranks on sets of size at most three have errors at
most $b=\max(\{0,m-\lambda(C)\}\cup\{\lambda(F):F\text{ a face}\})$
from their specified multiples of $m$.

Apply one linear map to dimension $3m$ injective on each of these
spans. For each span a maximal minor of the restriction is a nonzero
polynomial in the map entries, since a basis can be mapped to independent
vectors. Avoid the zeros of their product as in Lemma~\ref{proj}.
All larger sets contain an independent triple and now span between
$3m-b$ and $3m$ dimensions. The total span has dimension $3m$ by
the three axes of $C$. Proposition~\ref{transfer} gives both graph
realizations, with distance errors at most $4b$ at scale $m$ before
doubling or restricting scalars. In particular exact labels over an
extension of finite degree suffice.

\emph{From spaces to labels.}
We give bounds for a single realization with additive errors at most
$\mu<c$. Let $m$ be the smallest point dimension after translating
$O$ to zero. Thus $c-\mu\le m\le c+\mu$. Trim all point spaces to
dimension $m$. The kernel of the addition map from a formal direct sum
can only shrink on restriction. For two points its dimension was at most
$2(c+\mu)-(2c-\mu)=3\mu$, by the distance between them.
For the triples required to span $3c$ in Lemma~\ref{local}, it was at
most $3(c+\mu)-(3c-19\mu)=22\mu$. Every listed triple still spans
at most $2c+19\mu\le 2m+21\mu$.

Write $V_i$ for the trimmed axes and $Q$ for a trimmed edge space on
$ij$. Since $\dim(V_i+V_j)\ge2m-3\mu$,
\[
 \dim(Q\cap(V_i+V_j))\ge m-24\mu,\qquad
 \dim(Q\cap V_i),\ \dim(Q\cap V_j)\le 3\mu .
\]
Lift the first intersection by a linear section of the addition map
$V_i\oplus V_j\to V_i+V_j$. Each coordinate projection on the lift
has kernel of dimension at most $3\mu$, since addition embeds that
kernel in the intersection of $Q$ with the other axis. Take a
complement in the lift to the sum of the two kernels. On this subspace
of dimension at least $m-30\mu$ both projections are injective.
Thus its vectors have the form $(x,-xT_{ij})$ for an isomorphism
between the two axes, obtained by extending the negative of the
partial correspondence. Choose bases once per axis and inverse labels
on reverse edges.

The image under addition of the full graph of $-T_{ij}$ has dimension
at most $m$ and shares at least $m-30\mu$ dimensions with $Q$.
Replacing $Q$ by that image changes the dimension of any sum by
at most $30\mu$ in either direction. On each triangle the passage
from its three formal axes to the ambient space loses at most $22\mu$
dimensions by the kernel bound above. Consequently \eqref{cycle} gives
\[
 \begin{aligned}
 2m+\lambda(F)&\le 2m+(21+90+22)\mu &&(F\text{ a face}),\\
 2m+\lambda(C)&\ge 3m-(22+90)\mu .
 \end{aligned}
\]
Indeed the original trimmed edge triple for $C$ has deficiency at most
$22\mu$, and lifting to the formal axes cannot decrease its dimension
after replacement. Taking $\mu=0$ or $\mu=o(c)$ proves the converse.
\end{proof}

\topic{An obstruction on 22 vertices}
Take $K$ to be the complete graph on four vertices, with any one triangle
distinguished. This gives ten points, ten retained lines and two ends.
Here $M_K$ is the non-Desargues matroid \cite[Example~5.6]{mrs}.
Indeed, identify $p_i$ with the edge from $i$ to a fifth vertex
and $q_{ij}$ with $ij$. The dependent triples are the triangles of
the complete graph on five vertices except $C$.

B\'erczi et al.\ \cite[Corollary 7.13]{berczi} give a linear rank
inequality valid for folded skew-representable polymatroids and violated
by this matroid. In particular, it excludes approximation of its full
rank table by scaled subspace ranks. Here we bound the error directly
from the distances of the sparse graph.

Number $C$ by $1,2,3$ and the remaining vertex by $4$.
Translate the bottom to zero. Denote the point images for
$p_4,p_i,q_{i4},q_{jk}$ by $D,A_i,B_i,C_i$, respectively,
where $(i,j,k)$ runs cyclically through $(1,2,3)$.
The triples on retained three-point lines are
\[
 (D,A_i,B_i),\qquad (A_j,A_k,C_i),\qquad (B_j,B_k,C_i).
\]
In this argument divide all dimensions and ranks by the scale $c$.
Write $\eta$ for relative error. Each point has dimension within
$\eta$ of one, and two distinct points span at least $2-2\eta$.

For points $X,Y$ on a retained line with image $L$, the dimension of
$L$ modulo $X+Y$ is at most $4\eta$ by Lemma~\ref{join} on the path
from $X$ to $Y$ through $L$. Here the letters in a path denote the
corresponding vertices. A point $Z$ on that line has dimension modulo
$L$ at most $2+2\eta-\dim L\le4\eta$ by the path from the bottom to $L$
through $Z$. Consequently
\begin{itemize}
\item a third point on the line has dimension modulo $X+Y$ at most $8\eta$,
and all three span at most
$\dim L+3(2+2\eta-\dim L)\le2+10\eta$,
\item a point outside the line spans at least $3-7\eta$ together with
$X,Y$, since it spans at least $3-3\eta$ with $L$ by their distance.
\end{itemize}

Put $D_0=D\cap\bigcap_i(A_i+B_i)$, of dimension at least $1-25\eta$.
For $x\in D_0$ choose linear decompositions $x=a_i-b_i$ with
$a_i\in A_i$, $b_i\in B_i$ by taking sections of the difference maps.
The three differences
\[
 u_i=a_j-a_k=b_j-b_k\in H_i=(A_j+A_k)\cap(B_j+B_k)
\]
sum to zero. The kernel of $x\mapsto(u_1,u_2,u_3)$ lies in
$(A_1\cap A_2)+(B_1\cap B_2)$, of dimension at most $8\eta$ by the
pair bound. Thus its image has dimension at least $1-33\eta$.

Now $H_i+C_i$ lies in the intersection of $A_j+A_k+C_i$ and
$B_j+B_k+C_i$. Each has dimension at most $2+10\eta$ and their sum
contains $A_j+A_k+B_j$, of dimension at least $3-7\eta$. Hence
$\dim(H_i+C_i)\le1+27\eta$. Requiring $u_i\in C_i$ costs at most
$28\eta$ dimensions per index. This leaves at least $1-117\eta$
dimensions in the kernel of addition on $C_1\oplus C_2\oplus C_3$
(the formal direct sum). But two of these points have a retained
line missing the third, so that kernel has dimension at most
$3(1+\eta)-(3-7\eta)=10\eta$. We conclude that $\eta\ge1/127$.

\section{Encoding a word}\label{words}

Let $\Gamma=\langle X\mid R\rangle$ be a finite presentation and $w$
a word. Add a free letter $t$ and write
$z=[w,t]=wtw^{-1}t^{-1}$ without cancellation.
We construct a graph $K$ as above whose facial equations impose $R$
and whose triangle $C$ reads $z$.

\topic{Construction}
Start with a bouquet of squares, one per letter of $X\cup\{t\}$,
sharing just a base vertex. Each letter traverses its square in a fixed
direction, and its inverse in reverse. For every nonempty written
relator and for $z$, carry out the following steps separately. Write
$x_0,x_1,\ldots,x_L=x_0$ for its path, so $L$ is four times the word
length. Make a fresh polygon $y_0,\ldots,y_{L-1}$ and join each $y_i$
to $x_i$. Cone each square $x_i,x_{i+1},y_{i+1},y_i$, with indices
modulo $L$. To cone a cycle means to add a fresh centre joined to all
its vertices. For a relator cone the whole $y$-polygon as well.

For $z$ instead add a fresh triangle $C=h_0h_1h_2$ and join $y_i$ to
$h_i$ for $i=0,1,2$. The three consecutive arcs of the polygon cut out
by $y_0,y_1,y_2$ have lengths $1,1,L-2$. Cone each cycle consisting
of an arc, its two spokes and the corresponding edge of $C$. Leave
$C$ itself empty. Figure~\ref{drawing} shows the two operations.
Use $q_{h_0h_1},q_{h_1h_2}$ for the extra pair of
Section~\ref{sparse}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  dot/.style={circle,fill=black,inner sep=1.65pt},
  centre/.style={circle,fill=white,draw=coal,inner sep=1.55pt},
  radial/.style={thin,color=slate},rim/.style={line width=.9pt}]
 \begin{scope}[xshift=-3.55cm]
 \coordinate (a) at (-1.4,1.08); \coordinate (b) at (1.4,1.08);
 \coordinate (c) at (1.4,-1.08); \coordinate (d) at (-1.4,-1.08);
 \draw[rim] (a)--(b)--(c)--(d)--cycle;
 \foreach \u in {a,b,c,d} \draw[radial] (0,0)--(\u);
 \node[centre] at (0,0) {};
 \node[dot,label=above:$x_i$] at (a) {};
 \node[dot,label=above:$x_{i+1}$] at (b) {};
 \node[dot,label=below:$y_{i+1}$] at (c) {};
 \node[dot,label=below:$y_i$] at (d) {};
 \end{scope}
 \begin{scope}[xshift=3cm]
 \coordinate (a) at (-2.4,-.72); \coordinate (b) at (0,1.56);
 \coordinate (c) at (2.4,-.72); \coordinate (d) at (1.36,-1.34);
 \coordinate (e) at (0,-1.54); \coordinate (f) at (-1.36,-1.34);
 \coordinate (p) at (-.78,-.29); \coordinate (q) at (0,.55);
 \coordinate (r) at (.78,-.29);
 \draw[rim] (a)--(b)--(c)--(d)--(e)--(f)--cycle;
 \draw[rim] (a)--(p) (b)--(q) (c)--(r);
 \foreach \u in {a,b,q,p} \draw[radial] (-.84,.48)--(\u);
 \foreach \u in {b,c,r,q} \draw[radial] (.84,.48)--(\u);
 \foreach \u in {a,p,r,c,d,e,f} \draw[radial] (0,-.94)--(\u);
 \draw[line width=1.25pt] (p)--(q)--(r)--cycle;
 \foreach \u in {a,b,c,d,e,f,p,q,r} \node[dot] at (\u) {};
 \node[centre] at (-.84,.48) {}; \node[centre] at (.84,.48) {};
 \node[centre] at (0,-.94) {};
 \node[left] at (a) {$y_0$}; \node[right] at (c) {$y_2$};
 \node[above] at (b) {$y_1$};
 \node at (0,-.025) {$C$};
 \end{scope}
\end{tikzpicture}
\caption{One square of the strip (left) and the commutator cap (right).
Open circles are cone centres. The heavy triangle $C$ is empty.
The long lower arc is shortened.}
\label{drawing}
\end{figure}

There are no unintended triangles. Before coning, the bouquet and
polygons are triangle-free. A polygon vertex has just one neighbour in
the bouquet and consecutive vertices have distinct such neighbours,
even for immediate backtracking. The three last spokes form a matching.
Each coned cycle is induced among its vertices. In particular the
ends of the long arc are separated by two edges in the other direction.
As centres are pairwise nonadjacent, every triangle besides $C$ is
one of the prescribed cone triangles. The size, including faces, is
linear in the number of letters and the total written lengths.

\begin{lemma}\label{read}
For any group $H$, edge labels in $H$ (inverted on reversal)
with identity products on faces
give values of the generators satisfying all relators. The product on
$C$ is conjugate to the value of $z$, with consistent orientation.
Conversely any such generator values extend to labels with these
properties.
\end{lemma}
\begin{proof}
A coned cycle has identity boundary product, since the labels on its
rim telescope as successive quotients of the radial labels. Conversely
an identity boundary product allows the radial labels to be assigned
by successive multiplication. In the strip write $X_i,Y_i$ for
successive $x$- and $y$-edge labels and $S_i$ for the label from
$x_i$ to $y_i$. The equations are
$Y_i=S_i^{-1}X_iS_{i+1}$. Their product identifies the polygon product
up to conjugacy with the word in the bouquet loop products. The relator
caps impose the relations, while the three final cones identify the
product on $C$ in exactly the same way.

Conversely put each generator value on one edge of its square and use
identities on the others. Give every spoke identity label, copy the
path labels to the polygon and use each arc product on its edge of
$C$. The boundary products allow all cones to be filled.
\end{proof}

The lemma also applies to sequences of invertible matrices modulo
rank error $o(m)$. Indeed sequences with $\rk(A-I)=o(m)$ form a
normal subgroup of the product of the general linear groups, by
conjugacy invariance and $\rk(AB-I)\le\rk(A-I)+\rk(B-I)$.
Representatives of the same coset have rank distance $o(m)$, so
their defects from the identity differ by $o(m)$. Dimensions and
fields may vary. For the explicit construction use the stated rim
labels and assign radial labels successively. Among faces only the
last triangle of each relator cap can have a defect, equal to the
rank defect of its relator.

\section{The two decision problems}\label{decision}

Write $G(\Gamma,w)$ for the sparse graph $G_K$ just constructed,
with the presentation and spelling understood. We first record why
the extra letter $t$ is useful. If a permutation matrix $P$ moves
$m-f$ coordinates, choose an invertible diagonal matrix $D$ with
different entries at adjacent positions of each nontrivial cycle.
At most three nonzero values suffice by colouring each cycle.
Enlarge the field by a finite extension if necessary. Then
\begin{equation}\label{diagonal}
 \rk(PDP^{-1}D^{-1}-I)=m-f .
\end{equation}
Indeed the product is diagonal and a diagonal entry is one precisely
at a fixed coordinate.

\begin{theorem}\label{reduction}
These assertions hold over any field for both $G(\Gamma,w)$ and the full
graph of flats of $M_K$.
\begin{enumerate}
\item An exact realization exists if and only if $w$ survives in a finite
quotient of $\Gamma$.
\item A limiting realization implies $w\ne1$ in $\Gamma$. The converse
holds if $\Gamma$ is solvable. More generally it suffices to have
permutations on $m$ symbols for which each relator moves $o(m)$ symbols
and $w$ fixes $o(m)$ symbols along a sequence.
\end{enumerate}
\end{theorem}
\begin{proof}
In a separating finite quotient take the regular permutation action.
The image of $w$ has no fixed coordinate. Assign $D$ to $t$ in
\eqref{diagonal} and apply Lemma~\ref{read} and
Proposition~\ref{labels}. Conversely an exact realization
gives invertible labels, hence a linear representation of
$\Gamma*\langle t\rangle$ with $[w,t]$ nonidentity. Thus $w$ has
nonidentity image. The image
of $\Gamma$ is a finitely generated linear group. Mal'cev's theorem
\cite{malcev,nica} makes it residually finite, giving the required
finite quotient.

Given a limiting realization, apply Lemma~\ref{read} in the quotient
of matrix sequences described above. In this group the relators hold
and $[w,t]$ is nonidentity by its defect $m-o(m)$. Thus $w\ne1$.
For sufficiency from permutations, a permutation moving $b$ symbols
has rank defect at most $b$. Equation~\eqref{diagonal} makes the
defect of the exceptional product $m-o(m)$. Use the same construction,
then restrict scalars if needed.

Here are details supplying the permutations for solvable groups.
For every finite $S$ in such a group and $\delta>0$ there is a
nonempty finite set $A$ with
\begin{equation}\label{folner}
 |Ag\setminus A|\le\delta |A|\qquad(g\in S).
\end{equation}
In an abelian group the balls for $S\cup S^{-1}$ have at most
$(2n+1)^{|S|}$ elements at radius $n$ by counting exponent vectors.
Some successive size ratio is at most $1+\delta$, giving \eqref{folner}.
The property passes to extensions. For a normal subgroup $H$ take
a set $B$ in the quotient with error $\delta/2$ for the images of $S$
and choose lifts $s_b$. For $b,b'=b\bar g$ both in $B$, collect the
finitely many elements $s_b g s_{b'}^{-1}\in H$. Take $A_0$ in $H$
with error $\delta/2$ for them. In the disjoint union
$\bigcup_{b\in B}A_0s_b$, at most a fraction $\delta/2$ of the fibres
leave $B$ for each $g$, and the rest lose at most a fraction $\delta/2$
each. Induction along the derived series proves the assertion.

Apply \eqref{folner} to generators and inverses. Complete partial right
multiplication on $A$ by each generator to a permutation, using the
inverse permutation for its inverse. For a word of length $\ell$ at
most $\ell\delta |A|$ starting positions encounter a completion step,
since each prefix acts bijectively. Elsewhere the word acts by true
right multiplication. Let $\delta\to0$, repeating the action on disjoint
copies if desired. The relators and every fixed nonidentity word
have the required opposite behaviours.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
It remains to prove the negative assertions. Slobodskoi
\cite{slobodskoi} proved undecidability of the universal theory of
finite groups. To see the exact form needed, negate a universal
sentence and put its quantifier-free part in disjunctive normal form. Each
clause asks for equations $R=1$ and finitely many inequations
$w_j\ne1$. They hold simultaneously in some finite group exactly
when each $w_j$ separately survives in some finite quotient of
$\langle X\mid R\rangle$. Take the product of the separate witnesses,
or the trivial group for no inequations. Thus a decision procedure
for exact realizability would decide that universal theory.

For limits, fix a finitely presented solvable group with undecidable
word problem, supplied by Kharlampovich \cite{kh}. Its trivial words
are computably enumerable by listing products of conjugates of
relators and their inverses and freely reducing. Its nontrivial words
cannot also be computably enumerable, since running both searches
would decide the word problem. Theorem~\ref{reduction} maps a word to a graph admitting a
limiting realization exactly when the word is nontrivial.

The positive constructions work with $c=N/3$ and the restricted
matrices by Lemma~\ref{proj} and Proposition~\ref{labels}. The negative
directions allowed arbitrary scales and matrices. In particular the
same reductions apply even if the field may be chosen in a witness
or varied along an approximating sequence.
\end{proof}

\topic{No computable error threshold}
Fix any field. Even for graphs from the fixed solvable group there
is no computable $g\colon\mathbb N\to\mathbb Q_{>0}$ bounding the
positive infimum errors from below in terms of vertex count.
Otherwise, given $w$, enumerate matrix tuples over the prime field
and positive rational scales seeking error below this bound.
If $w\ne1$ the construction works over that prime field, with
scale $N/3$. If $w=1$ the search fails, since extending the field
preserves ranks. This would enumerate the nontrivial words. The same
argument works with the stated matrix restrictions by filtering the
search. Real orthogonal projections onto rational spaces have rational
entries by the Gram matrix formula.

\topic{Larger diameters}
For any fixed $D>3$ take the Cartesian product with a path of length
$D-3$. Distances add, since every step changes just one coordinate,
and the product remains bipartite. Restricting to one layer gives
necessity. For sufficiency use the constructed order $3c$ with
integral $c$, doubling first if needed. Append $D-3$ blocks of order
$c$, switching one more from zero to identity at each step.
Distances increase by $c$ per path step and the order is $Dc$.
Convert the resulting matrices as in Lemma~\ref{proj}. This proves the
same hardness at every such diameter.

\section{A graph with vanishing error and no exact realization}\label{gap}

Use the Baumslag--Solitar presentation \cite{bs}
\begin{equation}\label{bs}
 \Gamma=\langle a,s\mid sa^2s^{-1}a^{-3}=1\rangle,\qquad
 w=[a,sas^{-1}].
\end{equation}
K\"uhne, Pendavingh and Yashfe \cite[Section~6]{kpy} use the same
commutation obstruction to multilinearity in a comparison with
skew-linear matroids. Taking $S=\emp$ and $T$ the set of all primes
in \cite[Theorem 1.2]{ganz} also gives an exact versus limiting separation
at rank three, with absolute rank errors at most one over infinite
fields and at most logarithmic in the width over finite fields.
Here a concrete permutation construction keeps the additive errors
bounded even over a fixed finite field.

Write the powers as repeated letters and leave both commutators
unreduced in Section~\ref{words}. The relator and $[w,t]$ give
polygons of lengths $28$ and $72$. The bouquet has $10$ vertices
and $12$ edges. The two strips add $200$ vertices and $600$ edges.
The relator cap adds one vertex and $28$ edges. The last cap adds
six vertices and $6+4+4+73=87$ edges. Thus $K$ has $217$ vertices,
$727$ edges and $400+28+4+4+73=509$ faces. There are $944$ points,
$727+509+1=1237$ retained lines and two ends.

\begin{theorem}\label{example}
The resulting bipartite graph on $2183$ vertices has no exact
realization over any field. Over each fixed field its infimum error
\eqref{error} at order $N$ is $\Theta(1/N)$. The upper bound holds
at scale $N/3$, also for half-rank idempotents at even orders and,
over $\R$, for the projections and reflections of Theorem~\ref{main}.
\end{theorem}
\begin{proof}
In a finite quotient, if $a$ has order $n$, the conjugate elements
$a^2,a^3$ have equal orders. Thus $\gcd(n,2)=\gcd(n,3)=1$.
It follows that $s$ normalizes $\langle a\rangle$, so $w=1$ there.
Apply Theorem~\ref{reduction}.

For approximations, let $m=6k$ and let $a$ add one modulo $m$. Write
each symbol as $3(kh+u)+j$ with $h=0,1$, $0\le u<k$, $0\le j<3$.
First define a permutation $b$ by
\[
 (0,u,j)\mapsto(1,u,-j),\qquad
 (1,u,j)\mapsto(0,u+1,-j),
\]
reducing the last two entries modulo $k$ and $3$. Its square increments
$u$ and agrees with $a^3$ except at the six symbols with $u=k-1$.
The two orders of applying $a,b$ always have different final residues
$-j+1$ and $-j-1$. Each cycle of $b$ meets $h=0$ in one orbit of
$b^2$, so there are three cycles. At $(0,0,j)$ use the old successor of
$(0,0,j+1\bmod 3)$ instead, joining the cycles to one. The new
$b$ is $sas^{-1}$ for some permutation $s$. Its square disagrees
with $a^3$ on at most $12$ symbols, since a change on three inputs
alters a square on at most six. The two orders of applying $a,b$
now agree on at most six symbols. This bounds the fixed points of
$[a,b]$ by six.

The construction of Theorem~\ref{reduction} therefore has facial
defects at most $12$ and exceptional defect at least $m-6$.
Proposition~\ref{labels} gives distance errors at most $48$ at scale
$m$ before scalar restriction or doubling. The field extension can
be fixed independently of $k$. Indeed \eqref{diagonal} needs just
three nonzero entries. Each chosen minor in the common linear map
has degree at most one in any single map entry, by multilinearity in
its rows. Likewise in Lemma~\ref{proj} varying one entry of $H$
changes the restricted form by a rank-one update at most, so each
determinant has individual degrees at most one. The number of factors
in either product depends only on the graph. A field larger than both
counts and of size at least four suffices by successive root bounds.

After restriction and doubling we have orders $36ek$, where $e$ is the
fixed extension degree, and bounded additive errors at scale one third
of the order. To reach any sufficiently large $N$, take the largest such
order below or equal to $N$ and pad by a common block. For even $N$
use a half-rank projection on the spare coordinates. Changing the scale
to $N/3$ costs only a bounded additive error. Over $\R$ form the
reflections after padding.

Finally, let $\eta<1$ be the error in any order $N$ at scale $c$ and
let $l$ be the rank on a fixed edge. Then $l$ is a positive integer
and each rank differs from the integer $l\,d(u,v)$ by at most
$6\eta c$. Exactness is impossible, so $6\eta c\ge1$. A diameter
pair gives $3c(1-\eta)\le N$, whence $\eta\ge1/(2N+1)$.
\end{proof}

\section{An exposed face of the distance cone}\label{cone}

For $n\ge1$ and a fixed field let $\mathcal L_n$ be the closed conic hull of the
vectors $r(A)=\dim\sum_{i\in A}V_i$ on subsets of $[n]$, with
$r(\emp)=0$. Let $\mathcal D_X$ be the closed conic hull of rank
distances on labels $X$, allowing coincident matrices. In either cone
one may take limits of positive multiples of single configurations.
Indeed approximate the coefficients of any finite conic combination
by nonnegative rationals, clear denominators and take direct sums.

Take $X=2^{[n]}$ and define linear maps
\[
 (Lr)(A,B)=2r(A\cup B)-r(A)-r(B),\qquad
 (Rd)(A)=d(\emp,A).
\]
Use $[A,B,C]_d=d(A,B)+d(B,C)-d(A,C)$ and put
\[
 \Delta(d)=\sum_{A,B\subseteq[n]}
 \bigl([A,J,B]_d+[\emp,A,J]_d+[\emp,B,J]_d\bigr),
 \qquad J=A\cup B \text{ in each term}.
\]

\begin{theorem}\label{face}
The map $L$ identifies $\mathcal L_n$ with the exposed face
$\mathcal D_X\cap\{\Delta=0\}$, with inverse $R$. At $n=1$ this is
the whole cone, viewed as an improper face. For $n\ge2$ it is proper.
More generally a
linear inequality $\sum_A a_A r(A)\ge0$ holds on $\mathcal L_n$
if and only if
\begin{equation}\label{penalty}
 \sum_A a_A d(\emp,A)+\Big(\sum_A |a_A|\Big)\Delta(d)\ge0
 \qquad(d\in\mathcal D_X).
\end{equation}
\end{theorem}
\begin{proof}
For a subspace configuration take all its subset sums.
Lemma~\ref{proj} realizes their distances $Lr$ up to a common factor.
The three defects vanish and $RLr=r$. Continuity gives the same
statements on the closed cone.

For a single matrix configuration translate the empty label to zero
and take images $U_A$. Put $r'(A)=\dim\sum_{i\in A}U_{\{i\}}$.
Iterating \eqref{joinbound} in order of increasing prefixes of $A$
uses distinct ordered pairs of subsets. Since every defect is
nonnegative, contraction under addition gives
\[
 |r'(A)-d(\emp,A)|\le
 \rho\Big(\sum_{i\in A}U_{\{i\}},U_A\Big)\le\Delta(d).
\]
Hence \eqref{penalty} follows from the rank inequality, first on
generators and then on the closed cone. Evaluation on $Lr$ gives the
converse.

For any limit of rescaled distances with $\Delta=0$ in the limit,
the correspondingly rescaled $r'$ converge to $Rd$, so $Rd\in\mathcal L_n$.
The three tight triangles give $d(A,B)=2d(\emp,J)-d(\emp,A)-d(\emp,B)$,
hence $LRd=d$. The exposing functional is nonnegative throughout
$\mathcal D_X$. For $n=1$ each pair of subsets is equal or
includes $\emp$, so $\Delta$ vanishes identically. For $n\ge2$ the unit discrete metric
belongs to the cone by the complete graph construction, and gives
$[A,A\cup B,B]_d=1$ for distinct singleton sets $A,B$.
\end{proof}

The same cone is obtained with half-rank idempotents, or over $\R$
with the projections or reflections above. The closure matters.
The metric of Theorem~\ref{example} belongs to $\mathcal D_X$ on
its vertex set $X$. By extremality in Section~\ref{sparse}, any finite
nonnegative combination giving this metric would have a nonzero
term on that ray, an exact realization. Thus the conic hull misses
an extreme ray even of the ambient pseudometric cone.

\topic{Scope}
Here the graph is the input and matrix order is unbounded. The
reduction concerns exact equality and the infimum of the errors.
It gives no undecidability assertion for a prescribed positive tolerance.
We make no claim of optimality for the constant $1/127$ or of
minimality for the $2183$-vertex example.

\medskip\noindent{\footnotesize
This paper was developed and written by OpenAI Codex under Mack
Grenfell's direction. Codex checked the arguments and ran finite tests.
A companion Lean file verifies the permutation identities of Section~\ref{gap}
for every positive integer parameter. The main theorems have written proofs only.
There has been no human mathematical review or peer review.
No priority claim is made.\par}
\end{document}